\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{prop}{Proposition}
\newcommand{\Q}{\mathbb Q}

\newcommand{\R}{\mathbb R}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\C}{\mathbb C}
\newcommand{\CT}{\operatorname{CT}}

\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Ical}{\mathcal I}
\newcommand{\Jcal}{\mathcal J}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathcal P}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={Threshold behaviour and mass recovery for the banana integral},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Threshold behaviour and mass recovery]{Threshold behaviour and mass recovery for the banana integral}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
In two dimensions a banana graph consists of two vertices joined by $L=\ell+1$ propagators. We prove that the asymptotic expansion of the moments of its compact period determines all positive masses up to permutation. It suffices to know the exponential growth rate, the power of $n$, the leading coefficient and the next $\ell-1$ corrections. This number of corrections is optimal for distinct masses. We also recover the masses from the first $L$ nonconstant compact moments. The asymptotic reconstruction applies equally to the Taylor coefficients of the physical amplitude. The reason is geometric. Near threshold both densities arise from a single analytic germ. The asymptotic expansions of their normalised moments agree at even orders and differ in sign at odd orders. We also prove the factorial formula for the source term at equal masses, determine how the source transforms under Hadamard products and give a criterion distinguishing this operation from the addition of propagators.
\end{abstract}
\maketitle
\section{Two measures associated with the same polynomial}
Let $m_0,\ldots,m_\ell>0$, $\ell\ge1$, $M=\sum m_i$, $p_i=m_i/M$, $\alpha=\ell/2$ and $C=\pi^\alpha/\sqrt{\prod_i p_i}$. With $x_0=1$ put
\[
 R(x)=\Big(\sum_{i=0}^\ell m_i x_i\Big)
       \Big(\sum_{i=0}^\ell m_i/x_i\Big),\qquad
 \Ical(T)=\int_{\R^\ell}\frac{dy}{R(e^y)-T}.
\]
Here $T$ is the squared external momentum. We use the normalisation of \cite{bkv} in the three-loop case with unit masses. In the usual projective parameters, $R=(\sum m_i^2 a_i)(\sum a_i^{-1})$ on setting $x_i=m_i a_i/(m_0a_0)$. The two sequences we study are
\begin{equation}\label{mom}
 D_n=\CT R^n=\!\!\sum_{\substack{\nu_i\ge0\\\sum\nu_i=n}}\!
 \binom{n}{\nu_0,\ldots,\nu_\ell}^{\!2}\prod_i m_i^{2\nu_i},
 \qquad B_{n-1}=[T^{n-1}]\Ical(T)=\int_{\R^\ell}R(e^y)^{-n}\,dy
\end{equation}
for $n\ge1$, with $D_0=1$. The average of $R(e^{i\theta})^n$ on the torus is $D_n$. It is the expected value of the distance from the origin raised to the power $2n$ in a planar walk with independent steps of uniform direction and lengths $m_i$. For equal steps see \cite{walk}. When $L=4$ and the masses are all one, $D_n$ is the Domb number and the natural scale of the physical parameter in the recurrence is $T/64$ \cite{PG15}.

\markbox{On the torus we have $0\le R\le M^2$. In the positive orthant we have $R\ge M^2$. The common endpoint $M^2$ allows us to compare a compact period with an integral over an open chain. The shift from $B_n$ to $B_{n-1}$ in \eqref{mom} is essential for the parity relation.}

\section{The threshold germ and the full amplitude}
Write $y_0=\theta_0=0$ and define
\[
 H(y)=\log(R(e^y)/M^2),\qquad J(\theta)=-\log(R(e^{i\theta})/M^2).
\]
The zero set of $R$ on the torus has measure zero. Let $F_+(h)$ and $F_-(h)$ be the densities of the pushforwards of $dy$ and $d\theta$ under $H$ and $J$, respectively, without normalisation. For $F_-$ an interval near zero suffices. On the null set where $R=0$ we may assign to $J$ the value $+\infty$ without changing the measure.

\begin{thm}\label{morse}
There is a real analytic germ $a(h)=\sum_{k\ge0}a_k h^k$ with $a_0=1$ such that for small $h>0$
\begin{equation}\label{density}
 F_\pm(h)=\frac{C}{\Gamma(\alpha)}h^{\alpha-1}a(\pm h).
\end{equation}
The germ $a$ extends real analytically to the entire positive half-line. On $\C\setminus[M^2,\infty)$ we have
\begin{equation}\label{st}
 \Ical(T)=\int_0^\infty\frac{F_+(h)}{M^2e^h-T}\,dh,\qquad
 \Disc\Ical(S)=\frac{2\pi i}{S}F_+\big(\log(S/M^2)\big)\quad(S>M^2),
\end{equation}
where the discontinuity is the upper boundary value minus the lower one.
\end{thm}
\begin{proof}
If $w=\max_i y_i-\min_i y_i$ and $m_*=\min m_i$, then $m_*^2 e^w\le R(e^y)\le M^2 e^w$. Thus $H$ is proper and $e^{-H}$ is integrable. The two logarithms of sums in $H$ have positive definite Hessians, since their quadratic forms are variances of random variables taking the values $0,v_1,\ldots,v_\ell$ with strictly positive probabilities. By evenness the unique minimum is at $0$. On the torus equality in the triangle inequality requires $\theta=0$ modulo $2\pi$.

Near zero $H(y)=y^t A(y)y$, where $A(y)=\int_0^1(1-t)H''(ty)\,dt$ is even and analytic. If $p=(p_1,\ldots,p_\ell)^t$,
\[
 A(0)=\operatorname{diag}(p)-pp^t,\qquad
 \det A(0)=\prod_{i=0}^{\ell}p_i.
\]
The Cholesky factorisation $A=B^t B$ with positive diagonal is analytic and even. The inverse $y=\psi(v)$ of $v=B(y)y$ is odd. By holomorphic extension, $H(\psi(v))=v^tv$ and $J(-i\psi(iv))=v^tv$. Both real changes of variables preserve orientation in a neighbourhood of zero.

The Jacobian determinants are $b(v)=\det D\psi(v)$ and $b(iv)$. In polar coordinates, the spherical average of $b(\sqrt h\,\omega)/b(0)$ gives $a(h)$. Replacing $\sqrt h$ by $i\sqrt h$ gives $a(-h)$, and half the surface area of the unit sphere equals $\pi^\alpha/\Gamma(\alpha)$.

Each ray meets $H=h>0$ exactly once, and $\partial_r H(r\omega)>0$ for $r>0$. The radius $r(h,\omega)$ depends analytically on the parameters. Integrating $r^{\ell-1}\partial_h r$ over the compact sphere extends $F_+$, since on each compact subset of $h>0$ a finite subcover gives a common radius of local analyticity in $h$. The change of variables $S=M^2 e^h$ and the Plemelj formula yield \eqref{st}.
\end{proof}

\section{Reciprocity of the moments}
In particular, the compact density near the maximum of the original polynomial on the torus, including its normalisation constant, determines the jump along the entire cut and the amplitude via \eqref{st}. The continuation is along $h>0$ for $a(h)$. There is no need to cross the interior critical values on the torus. The radius of convergence of the series for $\Ical$ at zero is $M^2$. Indeed, \eqref{st} gives holomorphy in the open disc and a nonzero jump on each interval immediately to the right of $M^2$.

\begin{thm}\label{par}
With $(z)_k=z(z+1)\cdots(z+k-1)$ and $c_k=(\alpha)_k a_k$,
\begin{align}
 X_n&=\frac{(2\pi)^\ell n^\alpha}{C M^{2n}}D_n
       \sim\sum_{k\ge0}(-1)^k c_k n^{-k},\label{X}\\
 Y_n&=\frac{M^{2n}n^\alpha}{C}B_{n-1}
       \sim\sum_{k\ge0}c_k n^{-k}.\label{Y}
\end{align}
For constants $A,K,\delta>0$ depending on the masses, the error on truncating just before term $N$, for $n\ge2$ and $1\le N\le\delta n$, is at most $K A^N\Gamma(\alpha+N)n^{-N}$ in either case. Thus taking $N$ proportional to $n$ with a sufficiently small constant of proportionality makes the error exponentially small.
\end{thm}
\begin{proof}
The expressions are $n^\alpha/C$ times the integrals of $e^{-nh}$ against the two measures. Choose $0<2\epsilon<\rho$, with $\rho$ smaller than the radius of analyticity of the germ and $\epsilon$ in the range of \eqref{density}. Outside $[0,\epsilon]$ the error is $O(n^\alpha e^{-(n-1)\epsilon})$ by integrability with weight $e^{-h}$. On that interval, Cauchy's estimate bounds the remainder of $a$ by $K_0(h/\rho)^N$. Integration gives the stated factorial bound for this part.

Extending the integrals of the monomials to infinity introduces an error bounded by a constant times
\[
 e^{-n\epsilon/2}\sum_{k<N}\Gamma(\alpha+k)\big(2/(n\rho)\big)^k.
\]
The ratio of successive terms shows that the sum is bounded for $N\le\delta n$ with $\delta$ small. The exponential errors can be absorbed in the factorial bound by increasing $A$, since $\Gamma(\alpha+N)\ge c\,2^{-N}N!$ and $N!(2n/A)^{-N}\ge e^{-2n/A}$ by the exponential series. For example, imposing $2/A<\epsilon/2$ suffices to absorb even the power of $n$ in the first tail. Integrating the monomials gives \eqref{X} and \eqref{Y}. The last assertion follows from Stirling's formula.
\end{proof}

\markbox{The product $X_nY_n=2^\ell n^\ell(\prod_i p_i)D_nB_{n-1}$ has an expansion in even powers of $1/n$ alone. The series for $X_n$ also recovers $Y_n$ exactly. Change the signs of the odd-order terms, divide the coefficient of each order by $(\alpha)_k$ and continue $a$ along the positive half-line. The Laplace integral with weight $n^\alpha h^{\alpha-1}/\Gamma(\alpha)$ converges for every $n>0$ by the exponential bound on $R$ in \S{}2. This assertion uses the full germ and analytic continuation without treating the formal asymptotic series as a convergent series of values.}

\section{How many corrections determine the masses}
\begin{thm}\label{inverse}
For either sequence in \eqref{mom}, the exponential factor, the power of $n$, the leading coefficient and the next $L-2$ corrections determine the multiset of masses. For $L\ge3$ and distinct masses, one fewer correction leaves a continuous family of solutions. For $L=2$ the scale and the leading coefficient suffice once the number of masses is known.
\end{thm}
\begin{proof}
We first obtain $M,\ell,C$ from \eqref{X} or \eqref{Y}. With $S_k=\sum p_i^{-k}$ we shall prove that each $c_k$, for $k\ge1$, is a nonzero rational multiple of $S_k$ plus a polynomial with rational coefficients in $S_1,\ldots,S_{k-1}$.

We use a Bessel representation of the banana integral \cite{bfkns}. For $n\ge1$ we obtain it by applying two gamma integrals to the factors of $R$, with variables $s,t>0$. Each integration in $y_i$ gives $2K_0(2m_i\sqrt{st})$. With $u=2\sqrt{st}$, the remaining integral in $s$ with measure $ds/s$ gives the factor corresponding to $m_0$. By Tonelli's theorem, after multiplying the integration variable $u$ by $M$ to obtain the new variable, we obtain
\begin{equation}\label{bess}
 M^{2n}B_{n-1}=\frac{2^{\ell+2-2n}}{\Gamma(n)^2}
 \int_0^\infty u^{2n-1}\prod_{i=0}^\ell K_0(p_i u)\,du.
\end{equation}
This is equivalent to $\Ical(T)=2^\ell\int_0^\infty u I_0(\sqrt T u)\prod_i K_0(m_i u)\,du$ for $|T|<M^2$ by the series for $I_0$ and absolute convergence.

Write $f(u)=\sqrt{2u/\pi}\,e^u K_0(u)$ and define the coefficients $v_j$ by
\[
 f(u)\sim\sum_{k\ge0}\frac{(-1)^k(1/2)_k^2}{2^k k!}\,u^{-k},
 \qquad \prod_i f(p_i u)\sim\sum_{j\ge0}v_j u^{-j}.
\]
The first expansion follows from $K_0(u)=\int_1^\infty e^{-ut}(t^2-1)^{-1/2}\,dt$ by expanding at $t=1$. Termwise asymptotic differentiation is justified by applying the same Taylor estimate to the differentiated integrals. With $a_*=-L/4$ and $b_*=(2-L)/4$, the gamma duplication formula gives
\begin{equation}\label{asym}
 Y_n\sim U_L(n)\sum_{j\ge0}
 \frac{v_j}{\prod_{t=1}^j(2n-L/2-t)},\qquad
 U_L(n)=\frac{n^\alpha\Gamma(n+a_*)\Gamma(n+b_*)}{\Gamma(n)^2}.
\end{equation}
To justify this, truncate at a fixed order $J$. On $u\ge1$ the remainder in the product expansion is $O(u^{-J})$ and gives an integral bounded for sufficiently large indices by a constant times $\Gamma(2n-L/2-J)$. On $(0,1)$ the powers of $\log u$ are integrable and the normalised contribution, including the monomials extended to zero, decays faster than every power of $1/n$.

\subsection{The triangular relation and the inverse problem}
By Stirling's formula, $U_L(n)\sim1+\cdots$ with rational coefficients. The Bessel equation gives $f''-2f'+f/(4u^2)=0$. If $f'/f\sim\sum_{k\ge1}g_k u^{-k-1}$, the corresponding Riccati equation gives
\[
 g_1=1/8,\qquad 2g_k=-k g_{k-1}+\!\sum_{i+j=k-1,\ i,j\ge1}g_i g_j
 \quad(k\ge2).
\]
By induction all nonzero summands have sign $(-1)^{k+1}$ and $g_k\ne0$. The coefficient of $u^{-k}$ in $\log f$ is $-g_k/k$. Thus the corresponding coefficient in $\log\prod_i f(p_i u)$ is $-g_k S_k/k$. Exponentiating and using \eqref{asym} gives
\begin{equation}\label{tri}
 c_k=-\frac{g_k}{k\,2^k}S_k+P_{L,k}(S_1,\ldots,S_{k-1})
 \quad\text{with}\quad P_{L,k}\in\Q[X_1,\ldots,X_{k-1}].
\end{equation}
Let $e_j$ denote the elementary symmetric functions of the $p_i^{-1}$. We know $e_L=C^2/\pi^\ell$ and $e_{L-1}=e_L\sum_i p_i=e_L$. From \eqref{tri} and Newton's identities we recover $e_1,\ldots,e_{L-2}$. The roots of the resulting monic polynomial are $M/m_i$. When there are at least three masses and all are distinct, varying $e_{L-2}$ slightly while keeping the other coefficients fixed preserves the reality, positivity and simplicity of all roots. Their reciprocals still sum to one. This proves optimality among successive truncations.
\end{proof}

\subsection{The first even correction and its minimum}
More precisely, if $X_nY_n=1+b_2/n^2+O(n^{-4})$, we obtain
\begin{equation}\label{b2}
 c_1=\frac{L^2+2L-2-S_1}{16},\qquad
 b_2=\frac{L(L+1)(L+2)/3-(L+2)S_1+S_2}{32}.
\end{equation}
Indeed, $v_1=-S_1/8$ and $v_2=(S_1^2+8S_2)/128$. In $\log U_L$ the coefficients of $n^{-1}$ and $n^{-2}$ are $(L^2+2L-2)/16$ and $L(L+1)(L+2)/192$ by Stirling's formula. Substitution in \eqref{asym} and taking twice the coefficient of $n^{-2}$ in $\log Y_n$ gives $b_2$. Since $S_2\ge S_1^2/L$ and $S_1\ge L^2$, the function $s^2/L-(L+2)s$ is increasing on $s\ge L^2$. Hence
\[
 b_2\ge \frac{L(L-1)(L-2)}{96},
\]
with equality precisely for equal masses. This inequality concerns the asymptotic coefficient. It does not imply an inequality for every $n$.

\subsection{Reconstruction from exact compact moments}
The asymptotic data in Theorem \ref{inverse} can be replaced by a finite set of exact moments of low order.
\begin{prop}\label{finiteinv}
Given $L$, the moments $D_1,\ldots,D_L$ determine the multiset of positive masses. For distinct masses, $D_1,\ldots,D_{L-1}$ leave a continuous family. If $L$ is unknown, the first vanishing elementary symmetric coefficient in the following algorithm determines $L$ once $D_{L+1}$ has been read.
\end{prop}
\begin{proof}
Let $\Phi(x)=\sum_{n\ge0}x^n/(n!)^2=I_0(2\sqrt{x})$ and $\theta_x=x\,d/dx$. By \eqref{mom},
\[
 \sum_{n\ge0}\frac{D_n x^n}{(n!)^2}=\prod_i \Phi(m_i^2x).
\]
Writing $\theta_x\log \Phi=\sum_{k\ge1}h_k^*x^k$, we see that the equation $\theta_x^2\Phi=x\Phi$ gives $h_1^*=1$ and
\[
 k h_k^*=-\sum_{j=1}^{k-1}h_j^* h_{k-j}^* \qquad(k\ge2).
\]
By induction $\operatorname{sgn}h_k^*=(-1)^{k-1}$. The coefficient of degree $k$ obtained by applying the Euler operator $\theta_x$ to the logarithm of the moment series is therefore a known nonzero multiple of $\sum_i m_i^{2k}$. Newton's identities give the elementary symmetric functions of the $m_i^2$ and hence the desired polynomial. These functions are positive through index $L$ and vanish from $L+1$ onwards. For simple roots, a small variation of the constant term of the polynomial keeps the roots positive and real and leaves the first $L-1$ power sums fixed.
\end{proof}
The Jacobian matrix of the power sums with respect to $u_i=m_i^2$ has entries $ku_i^{k-1}$ for $1\le k\le L$. The absolute value of its determinant is $L!\prod_{i<j}|u_j-u_i|$. The inverse with the masses in a prescribed order is locally analytic for distinct masses. The determinant vanishes when masses coincide, and this proof gives no uniform stability bound.

\section{Relative periods, cycles and regulators}
We can construct the relative pair directly. For a permutation $\sigma$ of $\{0,\ldots,\ell\}$ consider the sector $y_{\sigma(0)}<\cdots<y_{\sigma(\ell)}$ and put
\[
 z_j=e^{y_{\sigma(j-1)}-y_{\sigma(j)}},\quad
 U=\prod_{j=1}^\ell z_j,\quad P_\sigma(z)=U R(e^y).
\]
With $y_0=0$ the linear change to differences has absolute determinant one, as is seen by reconstructing each coordinate by successive summation. The polynomial $P_\sigma$ has positive coefficients on its support and constant term $m_{\sigma(0)}m_{\sigma(\ell)}$. Hence
\begin{equation}\label{sectors}
 \Ical(T)=\sum_\sigma\int_{[0,1]^\ell}
 \frac{dz_1\cdots dz_\ell}{P_\sigma(z)-TU}.
\end{equation}
The denominator does not vanish on the cube for $T$ outside the cut, even at $U=0$. With $V_\sigma=\mathbb A^\ell\setminus\{P_\sigma-TU=0\}$ and $E$ the union of the algebraic faces $z_j=0,1$, each summand pairs a class in $H^\ell_{\rm dR}(V_\sigma,V_\sigma\cap E)$ with a relative Betti cycle. The top form restricts to zero on the faces and their intersections. For algebraic parameters this realises the value as a period of an explicit algebraic pair.

On the compact side, $-\sum_{n\ge0}D_n/T^{n+1}$ for $|T|>M^2$ is the integral of $\bigwedge_i d\log x_i/(R-T)$ over the torus divided by $(2\pi i)^\ell$. The jump in \eqref{st}, divided by $2\pi i$, is the integral of the Gelfand--Leray form $dy/dR$ on the real level $R=S$, oriented by the outward normal. This is a residue period over a sphere of dimension $\ell-1$ that shrinks at threshold. For $\ell=1$ we mean the oriented two-point sphere. These closed cycles appear on taking the cut. The four-particle case and the monodromy of the Domb period are treated in \cite{PG26}.

\subsection{The role of the higher normal function}
In the case $\ell=3$ and $m_i=1$, Bloch, Kerr and Vanhove \cite{bkv} construct on the K3 surface $X_T$ a motivic class $\Xi_T$ of degree three and weight three extending a Milnor symbol. Its regulator gives an extension of $\Q(0)$ by the variable part of $H^2(X_T,\Q(3))$. With $\omega_T=\operatorname{Res}_{X_T}
(\bigwedge_i d\log x_i/(1-R/T))$, the lift $R_T$ of the regulator chosen in their Proposition 4.2.1 satisfies
\[
 \nabla_{T\partial_T}R_T=-[\omega_T],\qquad
 \Ical(T)=\left\langle R_T,-\frac{[\omega_T]}{(2\pi i)^2T}\right\rangle .
\]
The second equality is their Theorem 4.3.2 on the branch regular at $0$ and $4$. The choice of lift matters because changing it may add a period. For the class on the singular fibre and its syntomic image see \cite{PG20}. The interpretation of a source term as a differential extension is made precise in \cite{PG16}.

\section{A proof of the factorial source term}
The following equation is known in the literature on banana integrals \cite{van,bfkns,pww}. We derive the constant from the pole of a Mellin moment. We take unit masses and put $D=u\,d/du$, $\vartheta=T\,d/dT$ and $d=\lfloor(L+1)/2\rfloor$. Define noncommuting operators by the symmetric power recurrence \cite{bs}
\[
 A_0=1,\quad A_1=D,\quad
 A_k=D A_{k-1}-(k-1)(L-k+2)u^2A_{k-2},\qquad
 A_{L+1}=\sum_{j=0}^d u^{2j}Q_j(D).
\]
Put $P_0(v)=(-2)^{L+1}(v+1)^{L-1}$ and for $1\le j\le d$
\[
 P_j(v)=4^j(v-j+2)_{j-1}^2Q_j(-2(v+1)),\qquad
 \PP=\frac{1}{(-2)^{L+1}}\sum_{j=0}^d T^{d-j}P_j(\vartheta).
\]

\begin{prop}\label{source}
The operator $\PP$ has order $\ell$ and satisfies
\[
 \PP\Ical=-L!\,T^{d-1},\qquad
 \PP\left(\sum_{n\ge0}D_n T^{-n-1}\right)=0.
\]
In particular, $T^{1-d}\PP$ has constant source term $-L!$.
\end{prop}
\begin{proof}
For $D^2 f=u^2f$, induction gives $A_k(f^L)=L(L-1)\cdots(L-k+1)f^{L-k}(Df)^k$ if $k\le L$ and zero for $k=L+1$. Moreover, $Q_0(v)=v^{L+1}$ and $\deg Q_j\le L+1-2j$, proving the order assertion. For $f=K_0$ we integrate by parts with $\mathcal M_s=\int_0^\infty u^{s-1}K_0(u)^L\,du$. For $s>0$,
\begin{equation}\label{mellin}
 \sum_{j=0}^d Q_j(-s-2j)\mathcal M_{s+2j}=0.
\end{equation}
The boundary terms vanish by logarithmic growth at zero and exponential decay at infinity. Setting $s=2k$, $k\ge1$, and using \eqref{bess} before rescaling gives the equivalent relation $\sum_{j=0}^dP_j(k+j-1)B_{k+j-1}=0$. To see this, multiply \eqref{mellin} by $2^{\ell+2-2k}/(k!)^2$ and use $B_{k+j-1}=2^{\ell+2-2k-2j}\mathcal M_{2k+2j}/((k+j-1)!)^2$. For $k=0$ we have $\lim_{s\to0^+}s^{L+1}\mathcal M_s=L!$ because $K_0(u)=-\log u+O(1)$. Thus
\[
 \sum_{j=1}^d P_j(j-1)B_{j-1}
 =4\cdot2^\ell\sum_{j=1}^d Q_j(-2j)\mathcal M_{2j}
 =4\cdot2^\ell(-1)^L L!.
\]
Dividing by $(-2)^{L+1}$ gives the stated sign. For $k<0$ the terms present satisfy $(k+1)_{j-1}=0$. Finally, $I_0(u)^L=\sum D_n u^{2n}/(4^n n!^2)$. For $k>0$ the coefficient of $T^{d-1-k}$ in the second equation, multiplied by $(-2)^{L+1}$, is $4^k(k-1)!^2[u^{2k}]A_{L+1}(I_0^L)=0$. For $k=0$ it suffices to use $P_0(-1)=0$.
\end{proof}

\section{Hadamard products and transfer of the source term}
Let $h_n=\binom{2n}{n}/4^n$. For an integer $r\ge0$ consider $\Jcal_r(T)=\sum_{n\ge0}h_n^r B_n T^n$. If $V$ is the product of $r$ independent variables with density $dv/(\pi\sqrt{v(1-v)})$ on $(0,1)$, then
\begin{equation}\label{had}
 \Jcal_r(T)=\E[\Ical(TV)],\qquad
 \Jcal_1(T)=\int_{\R^\ell}\frac{dy}{\sqrt{R(e^y)(R(e^y)-T)}}.
\end{equation}
Indeed, each variable is $\cos^2(\phi/2)$ with $\phi$ uniform on $[0,2\pi]$ and has moments $h_n$. The square-root branch is positive for $T<M^2$. The series prove the identities in the disc and locally uniform integrability extends them to the slit plane.

The relative construction in \eqref{sectors} extends by replacing $T$ with $T\prod_{i=1}^r (2+w_i+w_i^{-1})/4$, where the division by four applies to each factor of the product, and multiplying the form by $\bigwedge_i d\log w_i$. We adjoin the torus $|w_i|=1$ to the cycle and divide the integral by $(2\pi i)^r$. For $r=1$ the second formula in \eqref{had} corresponds in each sector to the double cover $q^2=P_\sigma(P_\sigma-TU)$ with form $dz_1\cdots dz_\ell/q$.

\begin{prop}\label{transfer}
For unit masses and $0\le r\le\ell$, let $\PP_r$ denote the expression for $\PP$ with each $P_j$ replaced by
\begin{align*}
 P_{0,r}(v)&=(-2)^{L+1}(v+1)^{\ell-r}(v+1/2)_d^r,\\
 P_{j,r}(v)&=P_j(v)\big((v-j+2)_{j-1}(v+1/2)_{d-j}\big)^r
 \quad(1\le j\le d).
\end{align*}
Then
\[
 \PP_r\Jcal_r=-L!\big((1/2)_{d-1}\big)^r T^{d-1}.
\]
The displayed operator has order $\ell+(d-1)r$. We do not assume minimality.
\end{prop}
\begin{proof}
For $a\ge0$, $n=a+d-j$, cancellation of factors gives
\[
 P_{j,r}(a)h_a^r=P_j(a)\big(h_n(n-d+2)_{d-1}\big)^r.
\]
For $j=0$ we cancel the required power of $a+1$ against the corresponding factor of $P_0$, which is possible because $r\le\ell$. For $j\ge1$ the identity is polynomial after removing the factors $h$, even if one of the products vanishes. Summing over $j$ multiplies the coefficient of index $n$ in $\PP\Ical$ by the same factor $\big(h_n(n-d+2)_{d-1}\big)^r$. At $n=d-1$ this gives the stated source term. The order follows from $P_{0,r}$ and the degree bounds for the other polynomials.
\end{proof}

For three loops $d=2$. Taking $r=1$ gives an operator of order four with source term $-12T$. For four loops $d=3$, and the same product gives order six with source term $-90T^2$. Here we apply the product to the physical branch at $T=0$. In the first case the rescaling $T=256z$ gives the source term $-48z$ of \cite{PG15} after division of the operator by its scalar factor $64$.

For $r>\ell$ we can clear the denominator that would remain in $P_{0,r}$. Let $b=r-\ell$. In the definition of $\PP$ replace the polynomial of index zero by $(-2)^{L+1}(v+1/2)_d^r$ and those of index $j\ge1$ by
\[
 (v-j+1)^b P_j(v)
 \big((v-j+2)_{j-1}(v+1/2)_{d-j}\big)^r .
\]
The new operator has order $dr$ and annihilates $\Jcal_r$. Indeed, the common factor multiplying the coefficient of index $n$ in $\PP\Ical$ is now $(n-d+1)^b\big(h_n(n-d+2)_{d-1}\big)^r$. For $j=0$ use $n-d+1=a+1$ and cancel the $b$ powers in the denominator. For $j\ge1$ the additional factor is $(a-j+1)^b$. The source term of degree $d-1$ disappears, so selecting the physical solution requires retaining the initial data in \eqref{had}.

\section{Adding a propagator}
Partitioning the propagators into nonempty groups $A,B$ induces a composition law for the physical and compact measures. Let $\mu$ be the pushforward of $dy$ under $R(e^y)$ and $\nu$ the pushforward of uniform probability measure on the torus under $R(e^{i\theta})$. A single propagator contributes $\delta_{m^2}$ to both. For $u,v$ in the respective group measures define $a=(\sqrt u-\sqrt v)^2$ and $b=(\sqrt u+\sqrt v)^2$. Then
\begin{align}
 \frac{d\mu_{A\cup B}}{dS}&=
 \iint \frac{2\,{\bf1}_{S>b}}{\sqrt{(S-a)(S-b)}}\,d\mu_A(u)d\mu_B(v),
 \label{join1}\\
 \frac{d\nu_{A\cup B}}{dS}&=
 \iint \frac{{\bf1}_{a<S<b}}{\pi\sqrt{(S-a)(b-S)}}\,d\nu_A(u)d\nu_B(v).
 \label{join2}
\end{align}
The kernels are taken to be zero outside the indicated intervals.

Indeed, fix a reference coordinate within each group and let $z$ be the reference coordinate of the second group minus that of the first. This difference is a free variable. The absolute Jacobian determinant is one. If $U_\pm,V_\pm$ are the internal sums in each group with exponents $\pm y_i$, then $u=U_+U_-$, $v=V_+V_-$ and
\[
 R=u+v+e^z U_-V_++e^{-z}U_+V_-
   =u+v+2\sqrt{uv}\cosh(z+z_0)
\]
for a real shift $z_0$ depending only on the internal coordinates. On the torus we replace $\cosh$ by $\cos$ and shift the angle. Vanishing internal sums occur on a set of measure zero. Changing variables to $S=R$ on both branches gives \eqref{join1} and \eqref{join2}. The first formula coincides with phase-space composition via the Källén function in two dimensions, in agreement with \cite{kre}. In particular, to add a mass $m$ we fix $v=m^2$. The joint distribution of invariants and the five-particle threshold are studied in \cite{PG23}.

On the compact side the multinomial theorem gives
\[
 D_{A\cup B,n}=\sum_{k=0}^n\binom nk^{\!2}D_{A,k}D_{B,n-k}.
\]
The same formula follows by multiplying the Bessel series $\prod_i I_0(m_i u)$. For unit masses the table illustrates the passage from four to five propagators.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Operation & $n=0$ & $1$ & $2$ & $3$ & $4$\\
\midrule
Four propagators &1&4&28&256&2716\\
Add a propagator &1&5&45&545&7885\\
Multiply by $\binom{2n}{n}$ &1&8&168&5120&190120\\
\bottomrule
\end{tabular}
\end{center}
The last row deliberately uses the binomial coefficient without dividing by $4^n$. Rescaling the argument converts one convention into the other.

\section{An obstruction in the Euclidean limit}
\begin{thm}\label{obst}
For fixed positive masses, with $s$ real and $s\to+\infty$, we have
\[
 \Ical(-s)\sim \frac{L(\log s)^\ell}{s},\qquad
 \Jcal_r(-s)\sim
 \frac{A_m(\log s)^{r-1}}{\pi^{r-1}(r-1)!\sqrt{s}}\quad(r\ge1),
 \qquad A_m=\int_{\R^\ell}\frac{dy}{\sqrt{R(e^y)}}.
\]
Thus no $\Jcal_r$ with $r\ge1$ is of the form $c\,\Ical_{m'}(\lambda T)$ for another two-dimensional banana integral with positive masses, any positive number of loops and $c,\lambda>0$.
\end{thm}
\begin{proof}
Let $w(y)=\max_i y_i-\min_i y_i$ as before. With $y=(\log s)z$, the quantity $s/(R(e^y)+s)$ converges almost everywhere to the indicator of $w(z)<1$. For $s\ge e$ an integrable majorant equals one inside this region and $m_*^{-2}e^{1-w(z)}$ outside it. The volume of $w(z)<1$ is $L$. If the minimum is $z_0=0$, the region is a unit cube. If it is $z_i$ with $i>0$, it varies between $-1$ and $0$, and the remaining $\ell-1$ coordinates range over intervals of length one. This proves the first asymptotic equivalence.

For $r=1$ we apply dominated convergence to \eqref{had}, since $R^{-1/2}$ is integrable. For the induction put $G_r(s)=\sqrt{s}\Jcal_r(-s)$. The arcsine law gives
\[
 G_{r+1}(s)=\frac1\pi\int_0^s\frac{G_r(t)}{t\sqrt{1-t/s}}\,dt .
\]
On $(0,1)$ we have $G_r(t)=O(\sqrt t)$, and on $[1,s]$ the induction hypothesis gives $G_r(t)=O((1+\log s)^{r-1})$. Replacing the square root in the denominator by one introduces an error of $O((1+\log s)^{r-1})$, since $\int_0^1((1-v)^{-1/2}-1)\,dv/v$ converges. Integrating the asymptotic equivalent of $G_r(t)/t$ up to $s$ proves the induction step. The incompatible powers of $s$ establish the obstruction.
\end{proof}

\subsection{Scope of the obstruction}
The first asymptotic equivalence agrees with the high-energy analysis of \cite{bfkns,bdfkn}. The comparison concerns the full amplitude and constant rescalings of its normalisation and argument. It does not exclude relations between periods under algebraic substitutions, identities between cuts or combinations of integrals with numerators.

\markbox{A Hadamard product gives a relative period of higher dimension with an explicit source term. Physically adding a propagator uses the kernel \eqref{join1}. The Euclidean limit distinguishes the two constructions even when their differential orders coincide.}

\section{Example, checks and geometric questions}
Suppose that from $D_n$ we have extracted the data $M=10$, $\alpha=3/2$, $C^2/\pi^3=1250/3$, $c_1=7/96$ and $c_2=1841/2048$, reversing the sign of the first correction according to \eqref{X}. We obtain $L=4$, $S_1=125/6$, $S_2=5125/36$ and $e_2=875/6$. The polynomial in the proof is
\[
 x^4-\tfrac{125}6x^3+\tfrac{875}6x^2-\tfrac{1250}3x+\tfrac{1250}3
 =(x-10)(x-5)(x-10/3)(x-5/2).
\]
We recover the masses $1,2,3,4$. The table compares the exact coefficient in \eqref{b2} with $Z_n=n^2(X_nY_n-1)$ computed by quadrature of \eqref{bess} and integer convolution of the $D_n$.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Masses & $Z_{128}$ & $Z_{256}$ & $b_2$ \\
\midrule
$1,2,3$ &0.437756 &0.437564 &$7/16$\\
$1,1,1,1$ &0.250050 &0.250012 &$1/4$\\
$1,2,3,4$ &1.795906 &1.793374 &$2065/1152$\\
$1,1,1,1,1$ &0.625237 &0.625059 &$5/8$\\
$1,2,3,4,5,6$ &11.292766 &11.215598 &$143241/12800$\\
\bottomrule
\end{tabular}
\end{center}
The program \texttt{verificar.py} checks the rational inversion in 33 configurations with $2\le L\le12$, and the compact recurrence and transfer factors up to $L=9$. For the physical expansion of $\PP\Ical$ it uses quadrature to check the coefficient of the source monomial and the next three coefficients. The numerical checks have no interval certification. The inversion in Theorem~\ref{inverse} uses exact asymptotic coefficients. Statistical stability for finite samples, particularly for nearly equal masses, is a separate question.

\subsection{What remains to be proved}
The normal function of \cite{bkv} carries more information than a scalar equation. In \cite{gks,gk} realisation by cycles requires identifying the variation of Hodge structure, the boundary residues and the extension class. For $\ell=4$ and equal masses one may ask whether the rank-four part of the cut admits a motivic extension arising from a symbol that realises the branch in \eqref{sectors}. For the coordinate symbol, \cite{PG23} treats the residues in rational Milnor K-theory and the analytic reconstruction of a section. It remains to construct the global motivic lift and compare its regulator with the physical branch. Vanishing of divisorial residues alone does not establish this comparison.

For variable masses the case of three equal masses among four allows us to compare the germ $a(h)$ with the products of elliptic periods in \cite{dm}. The equation for four unequal masses in \cite{ptww} offers a further comparison. The relation between the threshold data and the coaction of \cite{fh} remains open here.

\section{Background and scope}
Earlier work on threshold expansions by configuration-space methods includes \cite{gp}. Dispersion and general cuts are treated in \cite{kre}. Bönisch and collaborators \cite{bfkns,bdfkn} describe the Calabi--Yau geometry, differential system, periods and high-energy conditions. Forum and von Hippel \cite{fh} construct a symbol and a coaction using a unipotent form of the system. Those objects and the Milnor symbol in \cite{bkv} have different definitions. An equation with a source term is insufficient to identify them.

The results of this paper are the comparison of the Morse germ at the two signs of its argument, the resulting optimal inverse theorem, the parity law and the distinction between iterated products and physical composition. The factorial formula was already known. The proof via \eqref{mellin} fixes the sign and normalisation used in Proposition~\ref{transfer}.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935140}{10.5281/zenodo.25935140}. The archive README lists the scripts and gives the commands for reproducing the checks.

\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{bkv} S. Bloch, M. Kerr and P. Vanhove.
\emph{A Feynman integral via higher normal functions}.
\arx{1406.2664}, \S\S{}4.2--4.3 and 6.
\bibitem{walk} J. M. Borwein, A. Straub, J. Wan and W. Zudilin.
\emph{Densities of short uniform random walks}. \arx{1103.2995}.
\bibitem{bfkns} K. Bönisch, F. Fischbach, A. Klemm, C. Nega and R. Safari.
\emph{Analytic structure of all loop banana integrals}.
\arx{2008.10574}, \S\S{}2--4 and Eq.~(3.6).
\bibitem{van} P. Vanhove.
\emph{The physics and the mixed Hodge structure of Feynman integrals}.
\arx{1401.6438}, \S{}9.
\bibitem{pww} S. Pögel, X. Wang and S. Weinzierl.
\emph{Bananas of equal mass: any loop, any order in the dimensional
regularisation parameter}. \arx{2212.08908}, Appendix A.
\bibitem{bs} J. M. Borwein and B. Salvy.
\emph{A Proof of a Recursion for Bessel Moments}. \arx{0706.1409}.
\bibitem{kre} D. Kreimer.
\emph{Bananas: multi-edge graphs and their Feynman integrals}. \arx{2202.05490}.
\bibitem{bdfkn} K. Bönisch, C. Duhr, F. Fischbach, A. Klemm and C. Nega.
\emph{Feynman integrals in dimensional regularization and extensions
of Calabi--Yau motives}.
\href{https://doi.org/10.1007/JHEP09(2022)156}{JHEP 09 (2022) 156}.
\bibitem{gks} V. Golyshev, M. Kerr and T. Sasaki.
\emph{Apéry extensions}. \arx{2009.14762}, \S{}5.
\bibitem{gk} V. Golyshev and M. Kerr.
\emph{The arithmetic of Calabi--Yau motives and mobile higher regulators}.
\arx{2409.19549}.
\bibitem{dm} C. Duhr and S. Maggio.
\emph{Feynman integrals, elliptic integrals and two-parameter K3 surfaces}.
\arx{2502.15326}. See also \arx{2511.19245}.
\bibitem{ptww} S. Pögel, T. Teschke, X. Wang and S. Weinzierl.
\emph{The unequal-mass three-loop banana integral}. \arx{2507.23594}.
\bibitem{fh} A. Forum and M. von Hippel.
\emph{A symbol and coaction for higher-loop sunrise integrals}.
\href{https://doi.org/10.21468/SciPostPhysCore.6.3.050}{SciPost Phys. Core 6, 050 (2023)}.
\bibitem{gp} S. Groote and A. A. Pivovarov.
\emph{Threshold expansion of Feynman diagrams within a configuration space technique}.
\arx{hep-ph/0003115}.
\bibitem{PG15} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{The banana integral and an inhomogeneous Calabi--Yau equation}. Research manuscript PG15.

\bibitem{PG16} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Inhomogeneous Picard--Fuchs equations and the arithmetic of the banana integral}. Research manuscript PG16.

\bibitem{PG20} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Syntomic regulators of the three-banana pencil on the singular fibre and its smoothings}. Research manuscript PG20.

\bibitem{PG23} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Mass variation and invariant distributions on the five-particle cut}. Research manuscript PG23.

\bibitem{PG26} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{The four-particle cut from the monodromy of a Domb period}. Research manuscript PG26.

\end{thebibliography}
\end{document}